\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Minimax backward Euler steps for heat semigroups and spectral filters}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Minimax backward Euler steps]{Minimax backward Euler steps for heat semigroups and spectral filters}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={backward Euler, heat semigroup, spectral filter, phase-type distribution, Erlang distribution, minimax approximation}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We characterize the decreasing spectral filters for which $m$ equal
backward Euler steps, with the total time chosen freely, match or
improve every mixture of phase-type clocks of order at most $m$ at
every frequency. Failure of the criterion is witnessed on two
frequencies by a mixture of two step sizes. For the heat semigroup
we determine the unique minimax time on every spectral half-line
and compute the sharp first-order error. For fractional resolvents
the order of the resolvent determines whether a single step size is
optimal or a mixture recovers the target identically.
\end{abstract}
\maketitle

\section{Pointwise improvement}
A phase-type law of order at most $m$ is the law of the absorption
time of a finite, time-homogeneous continuous-time Markov chain with
at most $m$ transient states and almost sure absorption. The initial
distribution may charge the absorbing state. Allow arbitrary probability
mixtures of these laws, with the order bound imposed separately on
each component. Write $\mathcal R_m$ for their Laplace transforms
$r(x)=\mathbb E e^{-xT}$ and put
\[
 E_b(x)=(1+bx/m)^{-m},\qquad b>0.
\]
This is the transform of the sum of $m$ independent exponentials of
mean $b/m$. Products of up to $m$ backward Euler factors with unequal
steps, mixtures of these products and clocks with cycles all belong to
$\mathcal R_m$.

\begin{theorem}\label{point}
For every $r\in\mathcal R_m$ there is a $b\ge1$ such that for
every $x\ge0$, $E_b(x)$ lies between $r(x)$ and $e^{-x}$. If
$\mathbb E T\le1$, take $b=1$. Otherwise choose $b$ so that $E_b$
matches $r$ at its unique positive crossing with $e^{-x}$.
\end{theorem}

At fixed mean, Aldous and Shepp \cite{AS} proved variance
minimality of the Erlang law and O'Cinneide \cite{OC} proved its
minimality in convex order. In particular every competing clock of
the same mean has a larger or equal Laplace transform. Here the
mean is free and the sign of the approximation error changes.
We apply the variance inequality throughout an exponential tilt.
The following argument includes mixtures and arbitrary initial states.

\begin{lemma}\label{lemma1}
For $r\in\mathcal R_m$ the function $r^{-1/m}$ is concave on
$[0,\infty)$.
\end{lemma}
\begin{proof}
Write $h_i$ and $v_i$ for the mean and variance of the absorption
time from state $i$, with $h_0=v_0=0$ at absorption. If $J$ is the
next state and $\lambda_i$ the exit rate, then
$h_i=\lambda_i^{-1}+\mathbb E_i h_J$. Independence of the holding
time and $J$ gives
\[
 v_i=\mathbb E_i v_J+\mathbb E_i(h_i-h_J)^2.
\]
Iterating shows that $v_i$ is the expected sum of squared increments
of $h$ along the path to absorption. Indeed, the expected residual
variance tends to zero by finiteness and absorption. Erase the loops
of each path. At most $m$ increments remain, with sum $-h_i$, so
$v_i\ge h_i^2/m$. Conditioning and Jensen's inequality extend
$\operatorname{Var}(T)\ge(\mathbb ET)^2/m$ to initial distributions
and mixtures with finite second moment.

For $x>0$, weighting a chain by $e^{-xT}$ and normalizing preserves
the order bound. In fact let $u_i=\mathbb E_i e^{-xT}$ and $u_0=1$.
At state $i$ the new holding rate is $\lambda_i+x$ and the transition
probabilities are
\[
 p_{ij}\frac{\lambda_i u_j}{(\lambda_i+x)u_i}.
\]
The first-step equation gives row sums one, and multiplication along
a path gives the tilted law. The initial and mixing probabilities
are reweighted by their transforms. The tilt has finite moments,
so $(\log r)''\ge ((\log r)')^2/m$, which gives the claim by
differentiation and continuity at zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{point}]
For $x>0$ compare the two slopes
\[
 B(x)=\frac{m(r(x)^{-1/m}-1)}x,\qquad
 D(x)=\frac{m(e^{x/m}-1)}x .
\]
The first is nonincreasing from $\mathbb ET$ (possibly infinity)
and the second strictly increases from one to infinity. If they
cross, take $b$ equal to their common value. Otherwise take $b=1$.
In either case $b$ lies between the two slopes at every $x$, which
proves the assertion.
\end{proof}

\section{Which filters admit equal steps?}

Let $f:[0,\infty)\to(0,1]$ be continuous and strictly decreasing
with $f(0)=1$. A pointwise improvement for a transform $r$ means
one $E_b$ lying between $f$ and $r$ at every frequency. In particular
this improves absolute errors for every spectral measure at once.
Define
\[
 D_f(x)=\frac m x\left(f(x)^{-1/m}-1\right)\qquad(x>0).
\]

\begin{theorem}\label{criterion}
Every $r\in\mathcal R_m$ admits a pointwise improvement by equal
steps if and only if $D_f$ is nondecreasing. If this condition
fails there are two positive frequencies at which a mixture of
two Erlang laws of order $m$ interpolates $f$ while every single
choice of step size has strictly positive uniform error.
For this statement include $E_0=1$ among the equal-step rules.
\end{theorem}
\begin{proof}
Let $B$ be the nonincreasing slope of $r$ from the preceding proof.
If $D_f$ is nondecreasing, the closed intervals with endpoints
$B(x),D_f(x)$ intersect pairwise. Indeed for $x<y$ we have
$B(x)\ge B(y)$ and $D_f(x)\le D_f(y)$. Their common intersection
is nonempty by compactness in any one interval. Every $b$ in it
works because $E_b(x)$ decreases in $b$.

Conversely take $0<x<y$ with $D_f(x)>D_f(y)$. In the plane of
values at $x,y$, the Erlang curve is parametrized by the first
coordinate $u$ with second coordinate
\[
 g(u)=\left(1+\frac yx(u^{-1/m}-1)\right)^{-m},
 \qquad g(0)=0,\quad g(1)=1.
\]
For $u=f(x)$ the hypothesis gives $g(u)<f(y)<u$. The chord through
the curve points with first coordinates $(1-t)u$ and
$(1-t)u+t$ has height at $u$ varying continuously from $g(u)$
to $u$ as $t$ increases from zero to one. An intermediate chord
gives the two strictly positive, finite time parameters. No point
of the compactified curve hits the prescribed pair. This proves
strict separation in the uniform norm.
\end{proof}

\begin{corollary}\label{fractional}
For $f_\alpha(x)=(1+x/\alpha)^{-\alpha}$, $\alpha>0$, equal steps
have the improvement property precisely for $\alpha\ge m$.
For $0<\alpha<m$ the entire filter belongs to $\mathcal R_m$ via
\[
 f_\alpha(x)=\mathbb E E_{mU/\alpha}(x),\qquad
 U\sim\mathrm{Beta}(\alpha,m-\alpha).
\]
\end{corollary}
\begin{proof}
$D_{f_\alpha}$ is $m$ times a secant slope of
$(1+x/\alpha)^{\alpha/m}$. For the identity let independent
unit-rate gamma variables $V,W$ have shapes $\alpha,m-\alpha$.
Changing variables to their sum and the fraction $U=V/(V+W)$
factorizes the density into gamma of shape $m$ and the stated beta
density. Evaluate $\mathbb E e^{-xV/\alpha}$ conditionally on $U$.
\end{proof}

\begin{theorem}[Weighted errors on arbitrary spectral sets]\label{pairs}
Assume $D_f$ is nondecreasing. On a nonempty set
$K\subset(0,\infty)$ give each frequency a finite weight $w(x)>0$.
For every $\eta\ge0$ let
\[
 I_x(\eta)=\{b\in[0,\infty]:w(x)|E_b(x)-f(x)|\le\eta\},
 \qquad E_\infty(x)=0.
\]
The infimum of the weighted uniform error over $\mathcal R_m$ is
\[
 \sup_{x,y\in K}\min_{0\le b\le\infty}
 \max_{z\in\{x,y\}} w(z)|E_b(z)-f(z)| ,
\]
provided $K$ is bounded away from zero and $w$ is bounded above.
For finite $K$, an optimizing $b$ is obtained by intersecting the
intervals $I_x$ at this tolerance.
\end{theorem}
\begin{proof}
Theorem~\ref{criterion} reduces the problem to $E_b$. The stated
conditions imply weighted uniform convergence as $b\to\infty$, so
adjoining this endpoint does not change the infimum. At any finite
tolerance the intervals are closed in the compactified half-line.
A common point exists precisely when every pair intersects. Applying
this at the supremum in the display gives the formula. For finite
$K$ the endpoint $\infty$ cannot be optimal, since a sufficiently
large finite $b$ has $0<E_b(x)<f(x)$ at every point.
\end{proof}

\section{Minimax time and error}
For a nonnegative self-adjoint operator $A$ with spectrum contained
in $\{0\}\cup[\lambda,\infty)$, the spectral theorem gives
\[
 \|r(tA)-e^{-tA}\|\le\sup_{x\ge g}|r(x)-e^{-x}|,\qquad
 g=t\lambda,\quad t>0.
\]
Scalar operators show equality in the worst case over this class.
The optimized formula requires $m$ solves with the same operator
$I+btA/m$. For general semigroup approximation estimates see
\cite{GHT}.

\begin{theorem}\label{min}
For every $g\ge0$ the unique minimizing transform in $\mathcal R_m$
is $E_{b_m}$, where $b_m>1$ is the unique solution of
\begin{equation}\label{eq}
 \sup_{x\ge g}(E_b(x)-e^{-x})
 =\sup_{x\ge g}(e^{-x}-E_b(x)).
\end{equation}
Write $\epsilon_m(g)$ for this common error. Then
\[
 \lim_{m\to\infty}m\epsilon_m(g)=
 \min_{c\ge0}\sup_{x\ge g}e^{-x}|x^2/2-cx|.
\]
\end{theorem}
\begin{proof}
In \eqref{eq} the left side is positive and strictly decreasing,
since its positive maximum is attained at a finite $x>0$. The right
side starts at zero for $b=1$ and is strictly increasing once positive.
Both sides are continuous by uniform decay for $b\ge1$. The left
tends to zero (split at a small positive $x$), while the right stays
bounded away from zero. This gives existence and uniqueness within
the Erlang family. Theorem~\ref{point} gives optimality in the full
class. At the two oppositely signed error extrema any other minimizer
must agree with its improving Erlang transform. Thus its slope $B$
equals $b_m$ at both points and hence on the intervening interval.
Analyticity on $(0,\infty)$ gives uniqueness.

For bounded $c\ge0$ one has uniformly for $x\ge0$
\[
 m(E_{1+c/m}(x)-e^{-x})=e^{-x}(x^2/2-cx)+o(1).
\]
Taylor expansion suffices on compact intervals. For $x\le m$ use
$0\le x-m\log(1+x/m)\le x^2/(2m)$ and
$\log(1+x/m)\ge x/(2m)$, and differentiate $E_b$ in $b$ to bound
the left side by $(x^2/2+cx)e^{-x/2}$. For $x\ge m$ use
$m(2^{-m}+e^{-m})$. Taking $c=0$ gives error $O(1/m)$, so evaluation
at any fixed $x>g$ and inversion of $E_b(x)$ give $b_m=1+O(1/m)$.
The uniform expansion now yields the limit by taking subsequences
of $m(b_m-1)$ and comparing with every fixed $c$.
\end{proof}

\section{Congruence surfaces}
For the hyperbolic Laplacian $A$ off constants on a congruence
quotient of the upper half-plane, OpenAI \cite[Corollary~10.3]{O}
gives $\lambda=1/4$. At $t=4$ take $g=1$. To compute \eqref{eq},
test the endpoint, the limiting value zero, and the stationary points
in the interval. The latter solve the strictly convex equation
\[
 x+\log b-(m+1)\log(1+bx/m)=0.
\]
For example, at $m=4$ bisection gives $b_4\simeq1.224755$ and
$\epsilon_4(1)\simeq0.0243404$. Thus four solves with
$I+1.224755 A$ approximate $e^{-4A}$ to within $0.0244$ in operator
norm. For an elementary enclosure, at this rounded parameter the
stationary points lie in $(0.4714,0.4715)$ and $(3.2532,3.2533)$ by
opposite signs at the endpoints. Substituting $x=1$ and bounding
$E_b(3.2532)-e^{-3.2533}$ gives the stated tolerance.

\section*{Rational clocks and the quadratic scale}
Let $\mathcal D_m$ consist of rational Laplace transforms of laws
on $[0,\infty)$ with denominator degree at most $m$ after cancellation.
For harmonic clocks see Battagliola and Peralta (arXiv:2609.14612)
and X.~Li (Hexagon 2612.02950, Dirichlet profile).
We ask about the uniform error of Theorem~\ref{min} with free mean
and unrestricted poles.

\begin{slateconjecture}
For every fixed $g\ge0$,
\[
 \lim_{m\to\infty} m^2
 \inf_{r\in\mathcal D_m}\sup_{x\ge g}|r(x)-e^{-x}|
 =\min_{c\ge0}\sup_{x\ge g}e^{-x}|x^2/2-cx|.
\]
\end{slateconjecture}

The predicted coefficient comes from the first Dirichlet mode on a
frequency interval of length $\pi$. The problem is to force this
profile by Laplace error alone.

\begin{slatequestion}
For any clocks $T_m$ in the rational class whose uniform errors on
$[g,\infty)$ are asymptotic to the infima, must $m(T_m-1)$
converge weakly to the law with density proportional to
\[
 \left|\int_{-\pi/2}^{\pi/2} e^{isu}\cos s\,ds\right|^2
 \quad (u\in\mathbb R),
\]
even without a uniform moment assumption on the rescaled clocks?
\end{slatequestion}

\begin{slatequestion}
Return to $\mathcal R_m$ and let $\mathcal A_\theta$ contain all
finite matrices with numerical range in
$\{z:|\Im z|\le(\tan\theta)\Re z\}$, $0<\theta<\pi/2$.
What is the sharp limit of
$m\inf_{r\in\mathcal R_m}\sup_{A\in\mathcal A_\theta}
\|\mathbb E e^{-TA}-e^{-A}\|_{\rm op}$, with $T$ of transform $r$?
Does restricting to the equal steps $E_b$ preserve it?
\end{slatequestion}


\begin{thebibliography}{9}\raggedright
\bibitem{AS} D. Aldous and L. Shepp, \emph{The least variable phase
type distribution is Erlang}, Comm. Statist. Stochastic Models
\textbf{3} (1987), 467--473.
\bibitem{GHT} A. Gomilko and Y. Tomilov,
\emph{On convergence rates in approximation theory for operator
semigroups}, J. Funct. Anal. \textbf{266} (2014), 3040--3082.
\bibitem{OC} C. A. O'Cinneide, \emph{Phase-type distributions and
majorization}, Ann. Appl. Probab. \textbf{1} (1991), 219--227,
\href{https://doi.org/10.1214/aoap/1177005935}{doi:10.1214/aoap/1177005935}.
\bibitem{O} OpenAI, \emph{The grand Riemann hypothesis and the generalized
Ramanujan conjecture}, The arithmetic tensor curve, VII, Family 389,
December 30, 2026, \href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/VII/paper.pdf}{OAI:The-arithmetic-tensor-curve-VII-December-30-2026}.
\end{thebibliography}
\end{document}